\documentclass[11pt]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\input{glyphtounicode}
\usepackage[utf8]{inputenc}
\usepackage{amssymb}
\usepackage[margin=1.1in]{geometry}
\usepackage[hidelinks]{hyperref}

\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}

\theoremstyle{remark}

\IfFileExists{cm-super-t1.map}{}{\usepackage{lmodern}}

\title[Locally finite products of two subgroups]{Locally finite groups that are products\\ of a $p$-subgroup and a $q$-subgroup}
\author{Chris Ozols}
\date{December 24, 2026}

\begin{document}

\begin{abstract}
We give a negative answer to Problem 5.59 of the Kourovka Notebook, posed by B.~Hartley. For any two distinct primes $p,q$, every finite group embeds in a countable locally finite group $G=AB$ with $A$ a $p$-group and $B$ a $q$-group. In particular, $G$ can have an element of prime order different from $p$ and $q$. The theorem has been checked in Lean~4, with a different proof of its main step. The proofs were found by AI systems, as described in Section~\ref{sec:provenance}.
\end{abstract}

\maketitle

\section{Introduction}

B.~Hartley posed Problem 5.59 of the Kourovka Notebook~\cite{Kou}.
\begin{quote}
Let $G$ be a locally finite group which is the product of a
$p\hskip0.2ex $-sub\-group and a $q $-sub\-group, where $p$ and
$q$ are distinct primes. Is $G$ a $\{ p,q\} $-group?
\end{quote}
We take the product to be the set $AB=\{ab:a\in A,\ b\in B\}$. For a set $\pi$ of primes, a locally finite group is a $\pi$-group if the order of every finite subgroup has all its prime divisors in $\pi$. The answer is no for every choice of $p$ and $q$.

\begin{theorem}\label{thm:main}
Let $p$ and $q$ be distinct primes and let $H_0$ be a finite group. There is a countable locally finite group $G=AB$ containing a copy of $H_0$, where $A$ is a $p$-subgroup and $B$ is a $q$-subgroup.
\end{theorem}

Take $H_0$ cyclic of prime order $r\notin\{p,q\}$. Then $G$ has an element of order $r$. Such a $G$ must be infinite, since for a finite group $G=AB$ as in the question we have $A\cap B=1$ and $|G|=|A||B|$.

\subsection*{Earlier results}
A theorem of Ya.~P.~Sysak, quoted by Kazarin and Kurdachenko~\cite[Theorem~3.4.6]{KK}, says that a hyperabelian group which is the product of two $\pi$-subgroups is a $\pi$-group. Taking $\pi=\{p,q\}$ gives an affirmative answer for hyperabelian $G$.

The answer is also affirmative if both factors are FC-groups, that is, each element has only finitely many conjugates in its own factor. Indeed, $A$ and $B$ are locally nilpotent. Their finitely generated subgroups have prime power order, so every nontrivial quotient of such a subgroup has nontrivial center by the class equation. By Franciosi, de Giovanni and Sysak~\cite[Lemma~11]{FGS}, every finite subgroup of $G$ then lies in a finite subgroup $D=(D\cap A)(D\cap B)$. Thus $|D|=|D\cap A||D\cap B|$ has no prime divisors outside $\{p,q\}$.

For every ordered pair of distinct primes $p,q$, Henriksson~\cite[Theorem~1.2]{H1497} constructed a countable locally finite $\{p,q\}$-group which is the product of two $p$-subgroups and has elements of order $q$. That paper credits earlier examples, for special pairs of primes, to Sysak. It uses a $p$-group acting transitively by affine maps on an infinite vector space over $\mathbb F_q$, obtained as a union of finite actions.

Di Siena~\cite[Theorem~1.1]{DS} and Uyar~\cite[Theorems~1--3]{U} constructed locally finite groups containing any prescribed finite group and factored as products of two $p$-groups for the \emph{same} prime $p$. Both proofs arrange that each finite group in an ascending sequence is contained in the product of the two subgroups at the next stage. Uyar~\cite[Lemma~4 and Proposition~9]{U} first factors a single prescribed element in a finite overgroup. We use the same reduction for distinct primes.

\subsection*{Outline}
To factor an element $g$ of a finite group $H$, we impose the relation $ab=g$ by means of a square of groups. Two opposite corners represent the same vertex with group $H$. A truncated Magnus expansion gives a finite $p$-group and a finite $q$-group for the other two corners. We use the developability theorem of Bridson and Haefliger~\cite[III.C.4.17]{BH} to embed the vertex groups in the fundamental group. Euclidean squares give a cubical action, and hyperbolic quadrilaterals show that the group is word-hyperbolic. Agol's theorem~\cite[Theorem~1.1]{Agol} then gives a finite quotient in which the vertex groups still embed.

\section{The reduction to finite groups}

\begin{lemma}\label{lem:extension}
Let $p,q$ be distinct primes, $H$ a finite group, $A\le H$ a $p$-subgroup, $B\le H$ a $q$-subgroup and $g\in H$. There is a finite group $H'$ containing $H$ with a $p$-subgroup $P'$ and a $q$-subgroup $Q'$ such that
\[
 A\le P',\qquad B\le Q',\qquad g\in P'Q'.
\]
\end{lemma}

\begin{proof}[Proof of Theorem~\ref{thm:main} from Lemma~\ref{lem:extension}]
Start with $A_0=B_0=1$ in $H_0$. Given $H_n,A_n,B_n$, list the elements of $H_n$. Apply the lemma to the first element, and then to each successive element using the finite group and the two subgroups obtained at the preceding step. Call the final groups $H_{n+1},A_{n+1},B_{n+1}$. Since the two subgroups only increase, every factorization already obtained is preserved. Thus
\[
 H_n\le H_{n+1},\quad A_n\le A_{n+1},\quad B_n\le B_{n+1},
 \qquad H_n\subseteq A_{n+1}B_{n+1}.
\]
Put $G=\bigcup_n H_n$, $A=\bigcup_n A_n$ and $B=\bigcup_n B_n$. Then $G$ is countable and locally finite, since each $H_n$ is finite and every finite subset lies in some $H_n$. Likewise every finite subgroup of $A$ lies in a finite $p$-group $A_n$, and every finite subgroup of $B$ lies in a finite $q$-group $B_n$. The last inclusion gives $G=AB$.
\end{proof}

\section{A coset graph of girth at least five}\label{sec:girth}

For a group $R$, a subgroup $D$ and an element $t\in R$, let $\Gamma(R,D,t)$ have vertices the left cosets $xD$ and one edge from $xD$ to $xtD$ for each $x\in R$. We measure girth ignoring orientations and retaining all edges, so that a loop has length one and two parallel edges form a circuit of length two.

\begin{lemma}\label{lem:girth}
For every prime $\ell$ and every finite $\ell$-group $D$ there are a finite $\ell$-group $R$ containing $D$ and an element $t\in R$ such that $\Gamma(R,D,t)$ has girth at least five.
\end{lemma}
\begin{proof}
In the free associative algebra over $\mathbb F_\ell$ on letters $X_d$, $d\in D$, set all words of length at least five equal to zero. The shorter words, including the empty word, form a basis of the quotient. Let $J$ be the ideal spanned by the nonempty words. Since $J^5=0$, the inverse of $1+u$ for $u\in J$ is $\sum_{i=0}^4(-u)^i$. Thus $U=1+J$ is a group of order $\ell^{\dim J}$. Let $D$ act on the algebra by $d(X_e)=X_{de}$ and put
\[
 R=U\rtimes D,\qquad t=(1+X_1,1).
\]
Identify $D$ with the second factor. Under the bijection $(u,d)D\mapsto u$ the edge indexed by $(u,d)$ runs from $u$ to $u(1+X_d)$.

Suppose there is a circuit of length $1\le k\le4$. Reading its steps as right multiplications gives a product of $k$ elements $(1+X_d)^{\pm1}$ equal to $1$. Two consecutive steps with the same letter and opposite signs would traverse the same edge in opposite directions, which a circuit cannot do. Combining consecutive occurrences of each letter therefore gives
\[
 \prod_{j=1}^m(1+X_{d_j})^{n_j}=1,\qquad
 d_j\ne d_{j+1},\quad n_j\ne0,\quad \sum_{j=1}^m |n_j|=k.
\]
Let $s_j$ be the largest power of $\ell$ dividing $n_j$. Since $(1+X)^{s_j}=1+X^{s_j}$ in characteristic $\ell$, the lowest term of positive degree in factor $j$ is $(n_j/s_j)X_{d_j}^{s_j}$. This also holds for $n_j<0$, since inversion negates the first term of positive degree. The word
\[
 X_{d_1}^{s_1}\cdots X_{d_m}^{s_m}
\]
has degree at most $k$ and has $m$ maximal blocks of equal letters. Taking a constant term from any factor would leave at most $m-1$ blocks. Hence every factor contributes, and the block lengths force the indicated terms. Their coefficients have nonzero product in $\mathbb F_\ell$, a contradiction.
\end{proof}

\section{A square of groups}\label{sec:square}

Let $p,q,H,A,B,g$ be as in Lemma~\ref{lem:extension}. If $g\in AB$, take $H'=H$, $P'=A$ and $Q'=B$. Henceforth suppose $g\notin AB$. Apply Lemma~\ref{lem:girth} to $(p,A)$ and $(q,B)$ to obtain $(P,a)$ and $(Q,b)$, respectively. We shall use the group
\begin{equation}\label{eq:L}
 L=\bigl((H*_A P)*_B Q\bigr)/\langle\!\langle abg^{-1}\rangle\!\rangle .
\end{equation}
To prove that $H,P,Q$ embed in $L$, we realize $L$ as the fundamental group of a complex of groups.

\subsection*{The incidences}
We use complexes of groups over small categories without loops as in \cite[III.C.1.1, 1.3, 2.1]{BH}. There are six objects $V_H,V_P,V_Q,S_A,S_B,F$, with groups $H,P,Q,A,B,1$, respectively. Label the corners and sides of a square in cyclic order by
\[
 (v_0,v_1,v_2,v_3)=(V_H,V_P,V_H,V_Q),\qquad
 (S_0,S_1,S_2,S_3)=(S_A,S_A,S_B,S_B),
\]
where side $j$ joins corners $j$ and $j+1$, with indices modulo four. There is one arrow $e_{S,v}\colon S\to v$ for each of the four different pairs of a side label and an endpoint label. There are four arrows $f_j\colon F\to S_j$ and four arrows $c_i\colon F\to v_i$, distinct even when their targets agree. These are all the nonidentity arrows. The eight compositions are
\[
 e_{S_j,v_i} f_j=c_i\qquad (j=i-1,i),
\]
with $f_j$ applied first. The realization has one triangle for each such pair. Subdivide the square by joining its center to its corners and side midpoints, then identify the sides having the same label, matching their endpoint labels. This gives the realization. In particular the two radii $c_0,c_2$ remain distinct.

The group maps $\psi_e$ on the endpoint arrows are the inclusions. All other maps have trivial source group. For a composable pair $e,f$ the twist $z_{e,f}$ lies in the group at the target of $e$, with the convention $\psi_e\psi_f=\operatorname{Ad}(z_{e,f})\psi_{ef}$, where $\operatorname{Ad}(z)(u)=zuz^{-1}$ \cite[Definition~11]{LT}. We specify the inverses $d_{ij}=z_{e_{S_j,v_i},f_j}^{-1}$ by
\[
\begin{array}{c|c|cc}
 i&v_i&d_{i,i-1}&d_{i,i}\\ \hline
 0&V_H&g&1\\
 1&V_P&1&a\\
 2&V_H&1&1\\
 3&V_Q&1&b
\end{array}
\]
The conjugacy identities hold since each composite has trivial source group. There is no composable triple of nonidentity arrows, so the cocycle condition is vacuous.

\subsection*{The fundamental group}
In the maximal tree presentation \cite[III.C.3.7]{BH}, \cite[Proposition~21]{LT}, the generators are the local groups and a letter $T_e$ for each arrow. Besides the local group laws the relations are
\[
 T_e u T_e^{-1}=\psi_e(u),\qquad T_eT_f=z_{e,f}T_{ef},\qquad
 T_e=1\quad\text{for tree edges},
\]
where $u$ belongs to the source group of $e$ and the middle relation is for composable pairs. Take the four endpoint arrows and $f_0$ as tree edges. This identifies the copies of $A$ in $H,P$ and of $B$ in $H,Q$. Put $t_j=T_{f_j}$ and $w_i=T_{c_i}$. The relations $w_i=d_{ij}t_j$ give
\[
 w_0=gt_3=t_0=1,\qquad w_1=t_0=at_1,\qquad
 w_2=t_1=t_2,\qquad w_3=t_2=bt_3.
\]
Thus $t_1=t_2=a^{-1}$ and $t_3=g^{-1}=b^{-1}a^{-1}$. Eliminating the $t_j,w_i$ gives exactly~\eqref{eq:L}.

\subsection*{Local developments}
Give the square the Euclidean metric with side one. The realization is connected and has just one shape of triangle. We use the following form of the developability theorem \cite[III.C.3.9, 3.13, 4.11, 4.16--17]{BH}. Suppose a complex of groups has connected piecewise Euclidean realization with finitely many shapes. If the open star in the local development at each object is locally $\mathrm{CAT}(0)$, then the complex of groups is developable. Its local groups inject into its fundamental group and its simply connected development is $\mathrm{CAT}(0)$ with these local stars.

In dimension two, for Euclidean or hyperbolic cells of finitely many shapes, the local curvature bound $0$ or $-1$, respectively, is equivalent to every embedded circuit in every vertex link having length at least $2\pi$. Each link edge has length the corresponding angle. For a simply connected complex the bound gives $\mathrm{CAT}(0)$ or $\mathrm{CAT}(-1)$, respectively \cite[II.5.2, 5.4, 5.6]{BH}.

\begin{lemma}\label{lem:links}
The square of groups above is nonpositively curved. In the local links at $V_P,V_Q$, suppressing the subdivision points corresponding to face centers gives the underlying undirected graphs of $\Gamma(P,A,a)$ and $\Gamma(Q,B,b)$. At $V_H$ it gives a simple bipartite graph.
\end{lemma}
\begin{proof}
We compute the links using only the local groups. For a vertex object $v$ with group $K$, all arrows incident to $v$ end there. Its local link is the development in $K$ of the graph of incoming arrows \cite[III.C.1.17, 4.20--22]{BH}. Each arrow $u$ ending at $v$ gives directions indexed by the left cosets in $K$ of the image of its source group under $\psi_u$. For each decomposition $c_i=ef_j$ the graph has an arrow from $c_i$ to $e$ with value $z_{e,f_j}$ in $K$. In a coset development an arrow of value $z$ lifts uniquely from the source coset represented by $x$ and ends at the target coset represented by $xz^{-1}$ \cite[Definition~22]{LT}.

Write $D_{S_A}=A$ and $D_{S_B}=B$. The directions for $e_{S,v}$ are therefore $K/D_S$. Since $F$ has trivial group, each $c_i$ ending at $v$ gives a separate direction for each $x\in K$. The two triangles at this direction give link segments to
\[
 x d_{i,i-1} D_{S_{i-1}}\qquad\text{and}\qquad x d_{i,i}D_{S_i}.
\]
Suppressing the direction $(x,c_i)$ joins these two segments into an edge of length $\pi/2$. The rows $i=1,3$ give exactly the two graphs in the statement, of girth at least five.

At $V_H$ the vertices of the resulting graph are $H/A\sqcup H/B$. Rows $2$ and $0$ give, for each $x\in H$, the edges
\[
 \{xA,xB\},\qquad \{xA,xgB\}.
\]
Within a family, equal endpoints for $x,y$ give $x^{-1}y\in A\cap B$ or $x^{-1}y\in A\cap gBg^{-1}$, respectively. Both intersections are trivial since $p\ne q$. If the first edge for $x$ and the second for $y$ have equal endpoints, then $y=xu$ with $u\in A$ and $ug\in B$. This contradicts $g\notin AB$. Thus the bipartite graph has girth at least four.

At a side object $S$ the two endpoint arrows give two directions. The two arrows $f_j$ ending there each give $|D_S|$ directions. Each of the latter makes one triangle with each endpoint, so the link is the complete bipartite graph $K_{2,2|D_S|}$ with edges of length $\pi/2$. At $F$ the eight directions $c_0,f_0,c_1,f_1,c_2,f_2,c_3,f_3$ form a cycle in that order, with edges of length $\pi/4$.

All link circuits thus have length at least $2\pi$. Away from the central vertex of each open star, points are interior to triangles or to edges. At an interior point of an edge the link consists of arcs of length $\pi$ with the same two endpoints, one arc per incident triangle. These points too satisfy the local curvature bound.
\end{proof}

\section{The development and the finite quotient}\label{sec:quotient}

\begin{lemma}\label{lem:action}
For the data of Section~\ref{sec:square}, the natural maps of $H,P,Q$ to $L$ are injective. The group $L$ acts properly and cocompactly by cubical automorphisms on a $\mathrm{CAT}(0)$ square complex $X$ in which each of $H,P,Q$ fixes a vertex.
\end{lemma}
\begin{proof}
Lemma~\ref{lem:links} and the developability theorem give the injections and the simply connected $\mathrm{CAT}(0)$ development $X$. We describe how its triangles fit together. In the coset construction \cite[III.C.2.13, 3.13]{BH}, the lifts of an object with group $K$ are the cosets $hK$ in $L$, labeled by that object. The action is by left multiplication. An arrow $e$ lifts uniquely from the source coset represented by $h$ to the target coset represented by $hT_e^{-1}$.

Each lift $h$ of $F$ thus has eight triangles, one for each composition. They give a subdivided square whose interior is open in $X$ and disjoint from all other such interiors. Indeed each radius belongs just to the two triangles at that radius with the given center. The sides and corners have representatives $ht_j^{-1}$ and $hw_i^{-1}$, respectively, so the lists in order are
\[
 hA,\ haA,\ haB,\ hgB\qquad\text{and}\qquad
 hH,\ hP,\ haH,\ haQ=hgQ.
\]
The midpoint $kA$ determines the whole side from $kH$ to $kP$ since both endpoint arrows are in the tree. Likewise $kB$ determines the side from $kH$ to $kQ$. By the link descriptions every side and vertex belongs to a square.

The map of each closed square into $X$ preserves distances. Indeed, a segment between interior points maps to a local geodesic of the same length, since the interior is locally Euclidean. In a $\mathrm{CAT}(0)$ space every local geodesic is a geodesic and geodesics are unique \cite[II.1.4]{BH}. Distance preservation extends to the boundary by continuity, and the image is convex. Two distinct squares therefore meet in a convex subset of their boundaries made up of whole sides and vertices. If nonempty this is a single vertex or a common side, since a segment joining points on the boundary of a square lies in the boundary only if they lie on a common side. Thus forgetting the subdivision makes $X$ a square complex with the same metric.

The action preserves the squares and their labels. The identity cosets of $H,P,Q$ are fixed by the respective groups. The action on the centers of the squares is the regular action on $L$. The links are finite, so each point has a neighborhood $W$ meeting only finitely many squares. If $hW\cap W\ne\varnothing$, then $h$ sends some square meeting $W$ to a square meeting $W$. Each ordered pair determines at most one such $h$. Thus the action is proper, and it is cocompact since a single closed square meets every orbit.
\end{proof}

\begin{lemma}\label{lem:hyp}
The group $L$ of Section~\ref{sec:square} is word-hyperbolic.
\end{lemma}
\begin{proof}
Change the metric on $X$ by replacing each square by a hyperbolic quadrilateral. Take a right triangle in the hyperbolic plane with equal legs of length $s$, where $\cosh s=\cot(\pi/5)$. If $c$ is the hypotenuse and $\alpha$ either acute angle, the hyperbolic law of cosines \cite[I.2.7]{BH} gives
\[
 \cosh c=\cosh^2 s,\qquad
 \cos\alpha=\frac{\cosh s\,(\cosh c-1)}{\sinh s\,\sinh c}
 =\frac{\cosh s}{\sqrt{1+\cosh^2s}}.
\]
Thus $\alpha=\pi/5$. Double the triangle across the hypotenuse, placing its ends at the vertices of types $P,Q$. All sides have length $s$ and the angles are $\pi/2$ at the two vertices of type $H$ and $2\pi/5$ at the others.

The sides glue isometrically. The topology is unchanged, since the complex is locally finite and the cells are still closed disks with the same boundary identifications. Each $k\in L$ sends the quadrilateral indexed by $h$ to that indexed by $kh$ by the isometry matching corresponding corners. The action remains proper and cocompact. By Lemma~\ref{lem:links}, link circuits have length at least $4(\pi/2)$ at type $H$ and $5(2\pi/5)$ at types $P,Q$. The complex is simply connected with just one shape of quadrilateral, so the link criterion gives $\mathrm{CAT}(-1)$.

We show that the geodesic triangles in this metric are uniformly slim. The $\mathrm{CAT}(-1)$ inequality bounds distances between points on the sides by the corresponding distances in a comparison triangle in the hyperbolic plane. In such a triangle with positive side lengths $a,b,c$, let $\theta$ be the angle opposite $a$. For points on sides $b,c$ at equal distance $t\le (b+c-a)/2$ from their common endpoint, the law of cosines gives their distance $d$ by
\[
 \cosh d-1=\sinh^2 t\,(1-\cos\theta)
 =\frac{\sinh^2 t}{\sinh b\,\sinh c}\bigl(\cosh a-\cosh(b-c)\bigr)
 \le e^{2t-b-c+a}\le1,
\]
since $e^{-t}\sinh t=(1-e^{-2t})/2$ is increasing and $\cosh a\le e^a$. The two intervals so obtained from the ends of side $c$ have lengths $(b+c-a)/2$ and $(a+c-b)/2$, which sum to $c$. Thus every point of each side is within $\operatorname{arcosh}2$ of one of the other sides. Degenerate triangles satisfy the same bound.

By the \v{S}varc--Milnor lemma \cite[I.8.19]{BH}, a group acting properly and cocompactly by isometries on a length space is finitely generated and its orbit map is a quasi-isometry for the word metric. Hence a Cayley graph of $L$ for a finite generating set is quasi-isometric to this hyperbolic space. Indeed, the graph metric on the vertices is the word metric and every point of the graph is at distance at most one from a vertex. A geodesic space admitting a quasi-isometric embedding in a hyperbolic geodesic space is hyperbolic \cite[III.H.1.9]{BH}. Thus $L$ is word-hyperbolic.
\end{proof}

\begin{proof}[Proof of Lemma~\ref{lem:extension}]
It remains to treat $g\notin AB$. We use Agol's theorem \cite[Theorem~1.1]{Agol} in the formulation of Shepherd \cite[Theorem~1.1]{Shep}. If a word-hyperbolic group acts properly and cocompactly on a $\mathrm{CAT}(0)$ cube complex, it has a subgroup of finite index acting freely with special quotient. By Lemmas~\ref{lem:action} and~\ref{lem:hyp} this applies to $L$ acting on $X$ with the original Euclidean squares.

Let $U$ be such a subgroup and $N$ the kernel of the action of $L$ on the finite set $L/U$. Then $N$ is normal of finite index and $N\le U$. Since $H,P,Q$ each fix a vertex and $U$ acts freely,
\[
 N\cap H=N\cap P=N\cap Q=1.
\]
Thus $H'=L/N$ contains a copy of $H$. The images $P',Q'$ of $P,Q$ are a $p$-subgroup and a $q$-subgroup containing the images of $A,B$, respectively. The relation $g=ab$ gives $g\in P'Q'$.
\end{proof}

\newpage
\section{Formal verification and provenance}\label{sec:provenance}

\subsection*{Lean}
Theorem~\ref{thm:main} has been checked in Lean~4 (version 4.35.0) with Mathlib (commit \texttt{56a00585}). The formal statement is for all distinct primes $p,q$ and every finite group $H_0$, and it has no other hypotheses. It expresses local finiteness by saying that every finite subset of $G$ lies in a finite subgroup. The proof uses only the axioms \texttt{propext}, \texttt{Classical.choice} and \texttt{Quot.sound}.

The formal proof makes the same reduction to Lemma~\ref{lem:extension} but proves that lemma in a different way. It uses neither the developability theorem nor Agol's theorem. Instead it constructs a finite set on which $H$ acts faithfully, together with two permutations that give the factorization of $g$. The construction starts from permutation actions in which the two sides of the required relation give matching local labels, and it enforces equality of the corresponding points in finitely many rounds. Each round enlarges the set by a finite factor. The proofs given in Sections~\ref{sec:girth}--\ref{sec:quotient} have not been formalized, and neither have the affirmative cases described in this paper. The files are available at \url{https://coldharvest.io/run/168}.

\subsection*{Use of AI}
The mathematics in this paper was produced by AI systems, as follows.
\begin{itemize}
\item Claude Opus 5.6 (Anthropic) wrote an outline with the strategy of the proof: the reduction to one element, the coset graphs of girth at least five, the square of groups, and the use of Agol's theorem.
\item GPT-6.3 Astra (OpenAI), given that outline, wrote and criticized the proof in run 168 of ColdHarvest, a public record of AI attempts on open problems. The outline and the proof are both on that page, \url{https://coldharvest.io/run/168}.
\item GPT-6.3 Astra wrote the Lean proof, including its different proof of Lemma~\ref{lem:extension}. In separate sessions, the same model compared the formal statement with the problem.
\item GPT-6.3 Astra drafted the text of this paper from those sources. Claude Opus 5.6 checked the draft and also compared the formal statement with the problem.
\end{itemize}
The author built ColdHarvest and directed the work. To our knowledge, no human expert has checked the proofs.

\subsection*{Earlier work}
Besides the affirmative cases in Section~1, the answer is affirmative for every radical group $G$, that is, when $G$ has an ascending normal series with locally nilpotent factors. This follows from a theorem of H\"ofling~\cite[Theorem~4.3]{Hof}. To apply it, let $N$ be a normal subgroup of $G$. The images of $A$ and $B$ in $G/N$ intersect trivially since $p\ne q$, so $AN\cap BN=N$ and $N$ is factorized in the sense of that theorem. This gives its condition~(f). Its condition~(c), for the trivial normal subgroup and the set $\{p,q\}$, says that $AB=G$ is a $\{p,q\}$-group. Franciosi, de Giovanni and Sysak~\cite[Lemma~6]{FGS} had proved this when at least one factor is hyperabelian.

We found no earlier answer to Problem 5.59 in searches through December 24, 2026, but those searches were not exhaustive. The edition of the Kourovka Notebook dated December 14, 2026 lists the problem without a solution. We would be glad to hear of any work that we missed.

\end{document}